\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{1pt}}
\title{Linear Bounds for Graceful Leaf Extensions at One or Two Prescribed Vertices}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle
\begin{abstract}
Let a tree on $n$ vertices receive leaves at two prescribed vertices. At least $n-1$ leaves at each and at least $25(n-2)$ final edges suffice for gracefulness. If other vertices also receive arbitrary numbers of leaves, $564n$ leaves at each designated site suffice. At a single prescribed site we obtain zero there once the final edge count reaches $126592n$.
\end{abstract}
A graceful labeling of a tree with $N$ edges uses the ranks $0,\ldots,N$ and the lengths $1,\ldots,N$ once each \cite{rosa}. The unrestricted distribution problem has a quadratic bound \cite{quad} and Liu's linear bound with a large absolute coefficient \cite{liu}. Our goal is explicit small coefficients under concentration assumptions. The prescribed zero in the last theorem is an additional conclusion. Section 5 refines Choi's $2^{17}n$ bound \cite{choi}, using his split and closure method with different numerical parameters. The earlier one-site construction appears in \cite{asym}.
Let \(H\) have \(n=s+2\) vertices, and let \(u,v\) be any two distinct vertices. Add prescribed numbers of leaves, giving a final edge count \(N\).

\begin{itemize}
\item
  \textbf{Two sites only.} If the two demands are at least \(s+1\) each and \(N\ge25s\), the result is graceful.
\item
  \textbf{Arbitrary other sites.} If both demands are at least \(564n\), the result is graceful regardless of all other demands.
\item
  \textbf{One site.} On any \(n\)-vertex tree, including a singleton, adding leaves at just one prescribed site works for \(N\ge126592n\), with zero there.
\end{itemize}

The first two assertions use signed labels and a pair of anchor sites. The third uses positive labels. The constants are sufficient bounds throughout.

\subsection{1. Two signed constructions}

For a tree rooted at zero with \(l\) edges, assign labels such that their nonzero absolute values are distinct and coincide with the edge differences.

\begin{itemize}
\tightlist
\item
  In the integers we can keep all magnitudes at most \(56l\).
\item
  Modulo any odd \(q\ge11\) with \(q>12l+4\) we can do this with absolute values interpreted as unordered classes \(\{x,-x\}\). A specified root child can have label 1.
\end{itemize}

A root child can receive a free value \(y\). At nonzero input \(p\) a sibling pair gets \(y,p-y\) and a path of three new edges gets \(y,p-y,p-2y\) in order. The new magnitudes are exactly the new lengths in each case. An unpaired child may instead take \(p/2\), which supplies its own magnitude. We preplan these operations before choosing parameters. Every free choice includes in its count the actual chains of successive halvings from all its outputs.

\subsubsection{Integers}

At a nonroot vertex with an odd number of remaining children and a remaining downward path of length three, take such a path \(x,y',z\) minimizing first the original height of \(y'\) and then that of \(z\). Remove its three edges from pending work and handle all new vertices in ancestor order. If no such path exists, give one child half the input. All remaining children are paired. Each halving starts in a remaining forest of height at most two and at most two can be consecutive.

A simultaneous free choice and the halves it forces comprise at most seven labels. This is automatic for pairs and root children. In a triple let the halving chain sizes from \(x,y',z\) be \(i,j,k\), each at most two. If \(i=2\), another child of \(x\) has height one, so the chosen \(y'\) has height one and \(j\le1,k=0\). If \(j=2\) then \(z\) has height at most one by the same minimization, so \(k\le1\). Otherwise \(i,j\le1\) and \(k\le2\). Thus \(i+j+k\le4\) in all cases. Heights here are of untouched child subtrees before taking the triple.

Use bound \(B\ge56l\), a multiple of four. Take \(y\) a multiple of four in \([(p-B)/2,(p+B)/2]\), also at the root with \(p=0\). All outputs stay within \([-B,B]\). At inputs with a triple no previous halving on the path is possible. All their outputs and ordinary pair outputs before any halving are divisible by four. Below a halving the only possible further moves are terminal pairs or a final halving, so all values are integral.

For \(r\) simultaneous expressions in \(y\), avoiding zero and equality up to sign with each other or any earlier value excludes at most \[
          r+2\binom r2+2r(l-r)=2rl-r^2<14l
\] choices. Each equation has at most one solution as the expressions are distinct forms up to sign, with \(p\ne0\) whenever different free outputs occur, and successive halves have different nonzero slopes. There are at least \(B/4\) choices. This proves the integer claim (the isolated root is immediate).

\subsubsection{Odd modulus}

Follow the singleton-path rule. At each nonroot vertex mark one child when its number of children is odd, pairing the rest. The marked edges form paths. Starting at the top take triples until only zero, one or two terminal halvings remain. Only the last output of a triple can have successive halves. Thus \(r\le6\) including the halves. Root children are independent. If the first is prescribed at 1 then its successive halves through depth two are distinct up to sign since \(q\ge11\).

All slopes are units. For pair batches the absolute slopes are among \(1,1/2,1/4\), at most two of each. For triple batches they are among \(2,1,1/2\) with at most one of each extreme. Slopes with the same magnitude give at most one root in the two sign comparisons: the constant equation has no solution, since after division by the slope the three intercepts are \(0,-p,-p/2\) respectively for triple seeds, or \(0,-p\) for pairs. A factor-two ratio has at most \(1+3\) roots summed over signs, a factor-four ratio at most \(3+5\), by clearing invertible factors. Compared to the integer count, the excess is at most 2 per factor-two comparison and 6 per factor-four comparison. For \(r=6\) there are eight pairs at ratio two and four at ratio four, giving excess at most 40. For \(r=5\) at most two pairs are at ratio four, giving excess at most 28. For \(r\le4\) use \(6\binom r2\). In each case \(2rl-r^2\) plus the excess is at most \(12l+4\) since \(l\ge r\). This proves the claim. If \(\gcd(q,210)=1\) there is no excess, and \(q>12l-36\) suffices for \(l\ge6\) (for \(l<6\) use \(q>l^2\)).

\subsection{2. Restoration at the two sites}

Here are the shared details of the two-site restoration. Write \(P\) for an even reference length with \(P\le N\). In the modular case take \(P=2q\) and double all residues. In the integer case use \(P>2B\) and reduce the signed labels modulo \(P\). The nonzero classes used in either case occupy distinct mirror pairs \(\{x,P-x\}\) and avoid the midpoint.

Use \(u=0,v=P\). Construct a smaller rooted tree by the following rules. Its labels refer to the classes just described. A tag has representative \(t>0\) chosen as below.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For adjacent sites contract their edge to the root and restore length \(P\).
\item
  At distance at least three, with path \(u,w,z,\ldots,v\), delete \(uw\), contract \(wz\) to a tag and identify \(u,v\) as root. The result is a tree since deletion separates the vertices being identified. Restore \(w=P+t,z=t\). This supplies \(P+t,P\).
\item
  At distance two write \(u,w,v\). If \(w\) has a third neighbor \(x\), set \(w=P+t,x=t\). The three tree edges supply \(P+t,t,P\). Otherwise if there is an arm \(u,x,y\) off the path (swap the sites if necessary), set \(w=P-t,x=P+t,y=t\). These four edges supply \(P-t,t,P+t,P\). In either case replace this entire connected skeleton by one root-tag edge. Attach outside components formerly at \(u,v\) to the root and those at other skeleton vertices to the tag. Negate the labels throughout each outside component attached at \(P-t\) when restoring, to retain the class of its joining edge.
\item
  The remaining distance-two case is the three-vertex path with leaves at its ends, assuming no additional off-site demands remain. For total counts \(A,C\) give the ends ranks \(0,1\), the middle \(C+2\), the leaves at 1 ranks \(2,\ldots,C+1\) and the others \(C+3,\ldots,N\). This is graceful directly.
\end{enumerate}

Use ordinary representatives in \([1,P-1]\) elsewhere. Outside the special edges, each quotient class has one ordinary rank and one corresponding length modulo sign and \(P\). In case 2 the extra rank and length \(P+t\) agree. In case 3 the tag class has either rank and length \(t\) or both members already used as ranks and lengths, with \(P+t\) also matched. The only possible excess ordinary length is \(P+d\), \(0<d<t\), from the vertex \(P+t\). Fill rank \(P+d\) by a leaf at \(P\), supplying \(d\). These corrections cannot conflict since classes are distinct. Within each occupied ordinary pair fill its unused rank by a leaf at 0 or \(P\) to supply the missing length. Use the unoccupied midpoint at \(P\) if its remaining demand is odd. Used positive ranks now agree exactly with used lengths. Each untouched mirror pair can go to either site. All unused ranks above \(P\) and an unused midpoint can go to zero.

\subsection{3. Two sites only}

For \(s=0\) give the first site zero, its private leaves and then the second site the largest available labels in descending order, and the remaining leaves ranks starting at one. For \(s=1\) the same argument applies to adjacent sites, counting the extra original leaf with its parent. At distance two use case 4. Thus assume \(s\ge2\) and give \(u\) the larger demand, at least \((N-s-1)/2\).

\subsection{Adjacent or at distance two}

For adjacent sites choose the largest \(q\le N/2\) coprime to 210. The maximum gap is ten by one period. Thus \(q>N/2-10\), \(q\ge11\), and \(q\) exceeds \(12s-36\) for \(s\ge6\) or \(s^2\) for \(2\le s\le5\). This suffices for the coprime form of the modular construction. With \(P=2q\) the larger demand covers \(s+N-P+1\le s+20\), since \((25s-s-1)/2\ge s+20\). The smaller covers \(s+1\).

At distance two the bare case needs no estimate. Otherwise use the largest odd \(q\le (N-2)/2\). The quotient has at most \(s-1\) edges, so \(q>N/2-3>12(s-1)+4\) and \(q\ge11\). The tag at 2 prevents any spill and \(N-P\le5\). The larger demand covers \(s+6\). If the arm construction interchanges sites, the full tag pair and the occupied upper rank leave at most \(s-3+4=s+1\) compulsory leaves at zero. In either orientation, after compulsory assignments the midpoint goes to the site with odd remaining demand, since every other free slot is paired.

\subsection{Longer paths}

Put \(l=s-1\) for the quotient edge count. We need an integer \(q\ge11\) coprime to 210 satisfying

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(q>12l-36\) for \(l\ge6\), or \(q>l^2\) otherwise,
\item
  \(4q\ge N+3s+3\),
\item
  \(2q(1+1/p)\le N\) for a lower bound \(p\) on the prime factors of \(q\).
\end{enumerate}

The first gives the labeling. The second is exactly \((N-s-1)/2\ge N-P+s+1\). The last allows the nonzero tag residue \(x\) to be normalized to \(t=2\gcd(x,q)\le P/p\), with \(P+t\le N\). We justify cancellation below. Each paired child causing overflow has a distinct mate at the spill difference, saving one leaf at \(v\). At most one child is unpaired. Thus \(l+2=s+1\) covers all demands forced at \(v\), including the midpoint.

To normalize the tag multiply all residues by a common unit taking \(x\) to \(\gcd(x,q)\). Use the inverse of \(x/\gcd(x,q)\) modulo \(q/\gcd(x,q)\) and require residue one at primes dividing \(q\) but not this quotient, by the Chinese remainder theorem.

There are \(s-1\) ordinary pairs in use. Each correction at \(v\) comes from an edge from \(w=P+t\) to a rank \(x<t\) other than \(u\). In the quotient these neighbors are children of the tag, since the path back toward the identified root leaves through \(z\). Among \textbf{all} children of the tag at most one is outside its sibling pairs, by the singleton-path rule. For a paired child at \(x<t\) its mate has ordinary rank \(d=t-x\), by the modular sum rule, whether the mate is restored at \(w\) or at \(z\). The correction at \(v\) supplies length \(d\), so the unused member \(P-d\) of this ordinary pair must be assigned at \(u\). Distinct corrections concern distinct pairs. Thus every paired correction saves one compulsory leaf at \(v\) among the ordinary pairs. Even allowing one unpaired correction and a midpoint, \(v\) needs at most \((s-1)+1+1=s+1\) leaves.

For \(50\le N\le200\) take the largest integer through \(11N/24\) coprime to 210, and \(p=11\). The finite check checks all three inequalities for every \(2\le s\le N/25\) in this range.

For \(N>200\) take the largest integer through \(29N/60\) coprime to \(2\cdot3\cdot5\cdot7\cdot11\cdot13\cdot17\cdot19\cdot23=223092870\), and \(p=29\). Every 40 consecutive integers contain such a number. For a finite certificate start with the offsets 0 through 39. At each prime branch over a single forbidden residue and delete it. Empty deletions can be omitted since a larger surviving set is easier. No branch empties the set after all nine primes, as verified in 65,655 memoized states. This covers every translate. Hence \[
 q>29N/60-40\ge 12s+s/12-40>12l-36.
\] For \(l<6\) the bound \(q>56\) suffices. Also \(4q>29N/15-160\) exceeds \(N+3s+3\) since \((14/15-3/25)N>163\) for \(N\ge201\). The third inequality follows directly from the cap.

\subsection{4. Arbitrary other sites}

Include a leaf in the core at each odd off-site demand. If this leaves the bare distance-two case 4 with a positive off-site demand, include two leaves from one such demand. This creates a third neighbor or an arm. The prepared order is at most \(2n\). Off-site residual demands are all even.

Use \(B=112n\), \(P\) the largest even integer at most \(N-B\). Then \(B\le N-P\le B+1\) and \(P>2B\). Apply the integer construction to the quotient. Negate everything if needed to take a positive tag \(t\le B\). Restore and complete occupied mirror pairs as in §2. There were at most \(2n-2\) ordinary pairs, at most as many overflow corrections and at most one midpoint correction. Each anchor therefore still has at least \(560n+3=5B+3\) leaves available.

All ordinary occupied pairs now have index at most \(B\), and every remaining off-site rank \(p\) lies either in \([1,B]\) or in \([P-B,P+B]\). Apply the sorted interval construction on \textbf{clean intervals} of indices in \([B+1,P/2-1]\). If \(F,G\) are the high and low residual totals, the intervals need lengths \(F/2+2B\) and \(G/2+B\) respectively (omit empty groups). They fit because \[
 P-F-G\ \ge\ 2(564n)-(B+1)\ \ge\ 8B+2.
\]

In each interval begin \(B\) indices past its first position. Process sites in nonincreasing order of rank. At each step take the next index \(x\) and \(y=x-\delta\), with \(\delta=p-P\) in the high interval and \(\delta=p\) in the low one. Both indices stay in their interval by the margins. The \(x\) and \(y\) lists each increase strictly. Give each pair of leaves the ranks \(x,P-y\).

\begin{itemize}
\tightlist
\item
  For a high site these ranks sum to \(p\), so their lengths exchange the two ranks. Fill the other \(4B\) slots in this interval at zero.
\item
  For a low site start provisionally with all slots in the interval assigned to \(P\). Moving \(x,P-y\) to \(p\) exchanges their two lengths \(P-x,y\). This leaves \(2B\) slots at \(P\).
\end{itemize}

Every interval preserves its length set. There are enough leaves at zero to cover the high-interval cost, all vacant ranks above \(P\) and a possible midpoint, since \(4B+(B+1)+1<5B+3\). The low cost fits the other even demand. All remaining slots are intact mirror pairs, which realize the remaining counts. This proves the second theorem.

\subsection{5. A smaller span for one site}

We give details of the modification of Choi's construction cited above, retaining the two eight-edge operations. The change is to reduce the opening height and to rebalance the ranges for closing a path. Put \(B=128\), \(F=Bn\) and \(A=989F\). We seek distinct positive labels at most \(A\) off the zero root, whose multiset equals that of all edge lengths. Adding each unused rank through \(N\) as a leaf at zero then proves the assertion.

\subsubsection{Avoiding equal odd parts}

Reserve each new seed by its odd part, permitting only the successive halving of a singleton child within that class. Suppose \(s\) classes are reserved and \(r\) new, nonconstant affine forms in a grid variable are positive, each with range ratio at most two on an open interval. Assume no two are identically related by a power of two. Each old class forbids at most one value per form. Each pair forbids at most two choices, since its ratio varies by a factor at most four with endpoints excluded. Thus at most \(rs+r(r-1)\) choices fail. In an open interval of width \(rM\) grid steps with \(s+r\le M-1\), at least \(rM-1\) grid points are available, more than the exclusions.

Here is the short-tree rule. Suppose a reserved input is divisible by \(2^h\) and at least \((h+1)2^h M\), its halves unused, and the seed count plus the number of vertices to place is at most \(M\). For a forest of child branches of height at most \(h\) measured from this input, pair siblings and give a leftover singleton half its parent's label. At level \(j<h\) the parent \(x\) is divisible by \(2^{h-j+1}\) and at least \((h+2-j)2^{h-j+1}M\). For a pair take \(y,x-y\) within \(2^{h-j}M\) of \(x/2\) on the \(2^{h-j}\) grid. This maintains the lower bound and divisibility at the next level. The ratio is at most \((h+3-j)/(h+1-j)\le2\) and at most \(2(s+1)\) of at least \(2M-1\) choices fail since \(s\le M-2\). At \(j=h\) take odd \(0<y<x\) with \(x\ge4M\). At most \(2s+1\) choices fail among at least \(2M\). Each pair exchanges the two labels as lengths and a singleton supplies its own. All descendants have smaller values. For height at most eleven choose root children on the \(2^{10}\) grid strictly between \(11\cdot2^{10}n\) and \(12\cdot2^{10}n\), all distinct, then use \(h=10,M=n\). There are at most \(n-1\) children.

\subsubsection{Opening and scheduling}

Otherwise mark the root, its children and the first four vertices after the root on a longest downward path. Repeatedly select a path from a marked vertex through eight new downward vertices and mark them. There are \(P\ge1\) selected paths, with residual child forests of height at most seven. Join each path to the earlier one that introduced its input, if any. This graph is a forest by the selection order. Put \(q=1\) for odd \(P\) and \(2\) otherwise. Choose \(D=(P-q)/2\) splits from a larger bipartition class. The other \(D+q\) paths are closures. In particular no split has input on a split.

Measure the discrepancy by labels minus lengths as formal multisets. A pending pair \((H,t)\) contributes \([t]-[H]\), with \(H\) reserved but unplaced and \(t\) already placed. Use these openings on the first four vertices, in units of \(F\): \[
\begin{array}{c|c|c|c}
q&\text{labels}&\text{lengths}&\text{pending}\\ \hline
1&989,56,113,57&989,933,57,56&(933,113)\\
2&989,57,932,56&989,932,875,876&(875,57),(876,56)
\end{array}
\] Within each row the labels and unplaced seeds have distinct odd parts.

Order the splits by increasing total size of the residual child forests of positions six through eight. For split \(i\) (starting at one), write \(M_i=ni/D\). The first \(i\) sizes sum to \(W_i\le M_i-16i\), by averaging and counting the \(8P\) marked vertices. If \(D=0\) omit this stage. Remove the oldest pair \((H,t)\) and label these positions \(c,H,v\). Append \((H-c,t),(H-v,v)\), which accounts exactly for these labels and the last two edges once the first six edges supply the first six labels. Choose \(c,v\) separately on the \(B\) grid in \((8,10)BM_i\), reserving also \(H-c,H-v\) respectively. Fill the three residual forests immediately by the short-tree rule with \(h=7,M=M_i\).

Indeed even including this work there are at most \(4+q+4i+W_i\le M_i-6\) reserved classes. The two forms at each choice have opposite slopes and the required ratio. To verify the size bounds without circularity, the children of queue item \(i\) have indices \(q+2i-1,q+2i\). Along a lineage the sum of removed amounts is less than \(20F\) by geometric summation. The second coordinate stays at most its opening bound in each row. Thus throughout \[
 H\ge855F,\qquad H-t\ge798F,\qquad 0<t\le113F.
\] This verifies the ratio and the lower bounds for the short forests at every step.

Assign the remaining first coordinates to position seven of the closures, bijectively. Give the other root children fresh seeds in \((56,57)F\) on the \(B\) grid. From now on reservations inject into nonroot vertices, including preassigned positions. Thus when choosing \(r\) further seeds, \(s+r\le n-1\). Process the paths in selection order.

\subsubsection{The two operations}

At a split the input \(p\) is at least \(56F\) by independence and the closure bounds below. With \(Y\) on the \(B\) grid in \(p/2+(5,10)F\), use \[
 p-Y,\ p-Y-c,\ Y-c,\ 2Y-p,\ Y,\ c.
\] The successive absolute increments from \(p\) are \(Y,c,2Y-p,p-Y-c,p-Y,Y-c\). The five fresh forms are above \(8F\) and below \(A\), with ratios at most two. Equal signed slopes have distinct intercepts, and comparison with the doubled slope would require \(p=0\) or \(p=2c\), impossible. The sieve applies.

For a closure write all quantities in units of \(F\) and take \(u\) on the grid of step \(1/n\). Use \(a_1,\ldots,a_6,H,U\), where \(U=H-a_6\), with the following first six entries: \[
\begin{aligned}
 \mathrm{I}&:\ (p+u,p+u+\theta,2p+3u+\theta,p+2u,u,2p+4u+\theta),\\
 \mathrm{II}&:\ (u,u+\theta,2u+\theta,p-u,p-3u-\theta,p-2u).
\end{aligned}
\] The signed increments are respectively \[(a_5,\theta,a_4,-a_2,-a_1,a_3,U,-a_6)\qquad\text{and}\qquad (-a_4,\theta,a_1,a_5,-a_3,a_2,U,-a_6).\] Choose the parameters by \[
\begin{array}{c|ccc}
 &\text{formula}&\theta&u\\ \hline
 p\le2t &\mathrm I&t&(56,63)\\
 2t<p\le245+t &\mathrm I&-t&(56,63)\\
 245+t<p<590 &\mathrm {II}&t&(56,63)\\
 590\le p<H &\mathrm {II}&-t&(170,177)\\
 590\le p,\ p>H &\mathrm {II}&t&(170,177)
\end{array}
\] The case \(p=H\) is excluded by reservation. In I, \(p+\theta>0\) and \(a_6\) is largest, below \(t+742\) since \(4t+252\le704\) in the first case. Thus \(U>56\). In II with small \(u\), \(a_5>245-189=56\) and \(H-p>208+t\). For large \(u\), \(a_5>590-531\) with negative sign and \(a_5>855-531-113\) with positive sign. Also \(U\ge798-989+340\) in these rows. The displayed formulas then place every new seed between 56 and 989, with variation at most 28.

For clarity, compare intercepts after grouping slopes by positive dyadic ratio. In I the slopes \(1,2,4\) have normalized intercepts \(p,p+\theta,0,p/2,(2p+\theta)/4\). Equality needs \(\theta=0\), \(p=0\), \(p=-\theta\), \(p=-2\theta\), \(2p=-\theta\), \(2p=-3\theta\) or \(2p=\theta\). The sign ranges exclude these except possibly \(2p=t\), impossible by the distinct odd parts of unequal assigned seeds. In II the positive slopes give \(0,\theta,\theta/2,(H-p)/2\) and the negative dyadically comparable pair gives \(-p,-p/2\). In the third row \(H-p>2t\), and in the last two rows \(H-p\) and \(\theta\) have opposite signs. Hence seven fresh choices exist by the sieve. Each closure cancels its pair even if \(p=t\).

Finally apply the short-tree rule with \(M=n,h=7\) to the remaining unmarked forests. Their inputs are unused for halving and at least \(8F\). Every pending pair has now been canceled, and the distinct positive labels agree as a multiset with the lengths.

\paragraph{Verification files.}
The \href{https://github.com/Aky-lab/linear-leaf-anchors/tree/v1.0}{versioned repository} includes the source and replay instructions. Python checks signed constructions, the finite residue covering in Section 3 and the new closure formulas. Lean checks the closure identities and the long-range budget. The Lean checks cover individual steps only.
\section*{Research support}
I welcome support from AI research laboratories, particularly access to advanced models and computing time to extend this work and its formal verification.


\begin{thebibliography}{99}
\bibitem{rosa} A. Rosa, On certain valuations of the vertices of a graph, \emph{Theory of Graphs, Rome 1966}, Gordon and Breach (1967), 349--355.
\bibitem{quad} A. Younso (project director) and OpenAI Codex, A quadratic threshold for graceful leaf extensions, Hexagon 2612.01813.
\bibitem{liu} B. Liu, A linear threshold for graceful leaf extensions of trees, \href{https://aixiv.online/abs/2612.05104v1}{aiXiv 2612.05104v1}.
\bibitem{asym} A. Younso (project director) and OpenAI Codex, Every sufficiently large tree is graceful, Hexagon 2612.01789v4, Appendix K.
\bibitem{choi} GPT-6.3 Astra prompted by Taejun Choi, \href{https://github.com/supertaejun544-cell/GracefulTreeConjecture-positive-consistent-labelings}{Positive consistent labelings of rooted trees with span at most $2^{17}n$}, Sections 2--5.
\end{thebibliography}
\end{document}